%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage[unicode,breaklinks,hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\hypersetup{pdftitle={Uniform power-law bounds for finite Jordan-block chains under the Aluthge transform},pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 1; 3 November 2026; provisional candidate theorem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\T}{\mathcal T}
\newcommand{\CC}{\mathcal C}
\newcommand{\G}{\mathcal G}
\newcommand{\Zref}{\mathcal Z}
\newcommand{\up}{\operatorname{up}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\knorm}[1]{\norm{#1}_{K^{-1}}}

\newcommand{\dd}{\mathrm d}
\newcommand{\suppname}{\nolinkurl{ALUTHGE_FINITE_CHAIN_SUPPORT_VERSION_1.zip}}
\PaperTitle{Uniform power-law bounds for finite Jordan-block chains under the Aluthge transform}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{3 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
A fixed finite chain of Jordan blocks is joined by positive entries of
maximum size $\mu$. For ordinary half-Aluthge iteration in a specified moving
triangular gauge, we obtain a calibrated positive bidiagonal reference and a
bound $C[(m_0+1)^{-\rho}+\mu^\eta]$, uniform for all integer times $m\ge m_0$,
for each rational $0<\rho<1/2$ and some $\eta>0$. Constants depend on the fixed block sizes,
with no lower bound on a joining entry or ratio and no merger waiting-time
factor. The extension to any fixed number of blocks rests on an all-order
cut-class identity: each relative higher-coordinate class is linear in itself
and polynomial in disjoint proper classes. This gives entry without assuming
a relative-coordinate tube in advance. Finite-order polynomial prefix bounds,
exact adjacent-block calibration and logarithmic non-expansion then control
the whole future. Constants have terminating constructions; practical accuracy
certificates and uniformity in growing dimension are not asserted.
\end{abstract}
\PaperAssuranceStatus{The theorem is a provisional candidate supported by
the written argument and finite exact and floating checks. An adversarial AI review examined the first draft of this manuscript and found no required
mathematical correction. No human mathematical examination or formal
verification of this general finite-chain theorem is recorded. The argument still needs verification
sufficient to treat it as established; finite checks and the author's
AI-assisted reconstruction do not supply that assurance. The supporting
record states the imported results, standard analytic assumptions and actual
scope of each check.}
\input{sections/introduction}
\input{sections/results}
\input{sections/filtration}
\input{sections/prefix}
\input{sections/reference}
\input{sections/comparison}
\input{sections/assurance}
\appendix
\input{sections/constants}
\clearpage

\input{sections/references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}\label{sec:introduction}

General convergence of iterated Aluthge transforms is known
\cite{APS}. A degenerating chain of Jordan blocks raises a quantitative
question: can one calibrated profile approximate the entire iteration,
uniformly even when the joining entries have very different sizes? The
one-link and three-block problems were studied in
\cite{OneLink,Separated,Balanced,Transition,Quantitative}. The closest
precursor, \cite{FourBlock}, proves a uniform four-block comparison and
identifies its strict merger hierarchies. Here we prove the comparison for
every fixed finite chain. The transform parameter stays at one half;
it is the initial joining entries that shrink.

Related convergence results include Huang--Tam \cite{HT}; rate issues are
already discussed in the preprint version of Antezana--Pujals--Stojanoff
\cite[Section 6.1 of arXiv:0711.3727v1]{APS}. Izumi's continuous analogue
uses a vanishing transform parameter \cite[Introduction and Appendix A]{Izumi},
whereas Antezana--Lim study invertibility and inverse-transform dynamics
\cite{AL}. Nilpotent-orbit cores and their continuous-flow geometry are
classical \cite[Proposition 2.21 and Theorem 5.2]{SV}. These are context;
our estimate concerns shrinking initial joins at the fixed half transform.

Grouping a longer chain into four larger pieces does not reduce this problem
to the four-block theorem. A grouped piece contains small internal joins and
is not a unit Jordan block. A constant depending on those internal joins
would lose the uniformity sought here. The extra parameters must therefore
be retained through the entry argument.

The central step is an all-order version of the precursor's cut filtration.
A \emph{cut} is an original boundary between two neighboring blocks. Divide
each higher entry by the product of first-superdiagonal links along its path,
and classify the resulting relative coordinates by the cuts that path crosses.
Only consecutive sets of cuts occur. At the disconnected background, the
exact update of one class is linear in that class and polynomial in disjoint
proper classes. Extracting these coefficients before bounding the trajectory
avoids a circular assumption of entry into a small relative-coordinate tube.
Induction on the number of crossed cuts then gives entry for every fixed
chain length. Section~\ref{sec:filtration} gives the identity and a five-block
example in which two disjoint pairs of cuts force the longest class.

The second step retains enough derivatives uniformly on the signed parameter
cube. With $k$ blocks, at most $k-1$ cut divisions followed by a parameter
Hessian require matrix derivatives through order $k+1$. The full multilinear
chain rule and energy decay give polynomial growth at every fixed order.
Positive first-link multipliers and sign symmetry turn this into a quadratic
relative-prefix estimate. This extends the finite-order construction in
\cite[Section 4 and Appendix B.1]{FourBlock}; no new general principle of
polynomial variational growth is claimed.

The remaining machinery is inherited, with its hypotheses checked at the
general-chain scope. We use the dimension-dependent energy, analytic
path-division and layer estimates of \cite[Appendix A]{FourBlock}; the
weighted cut product already used in \cite[Section 4]{Separated} and
\cite[Section 5.2]{FourBlock}; and the direct, non-expansive logarithmic
comparison in \cite[Section 6.1]{FourBlock}. Its forcing has a finite total
integral. That fact, rather than a positive contraction rate, prevents a
waiting-duration factor. The reference is constructed with any prescribed
finite list of positive entrances. An \emph{entrance} is the leading past
amplitude of a reference cut link; its normalization is fixed exactly by the
adjacent original blocks.

Two identities explain why this comparison can be uniform through long
merger waits. In the path-divided coordinates, the distance-$\ell$ linear
layer $L_\ell$ is Metzler (its off-diagonal entries are nonnegative) and
\[
 \mathbf1^T L_\ell\le-\frac{\ell-1}{2}\mathbf1^T,\qquad \ell\ge2,
\]
for arbitrary first links, not only near a core. Thus higher relative
coordinates have at least a half-unit linear decay rate. Let $K$ have
diagonal one and neighboring entries $-1/2$. For two positive squared-link
solutions of $v'=\diag(v)(\mathbf1-Kv)$ and
$w'=\diag(w)(\mathbf1-Kw)$, put $\xi=\log v-\log w$. Then
\[
 \frac12(\xi^TK^{-1}\xi)'
 =-\sum_i(\log v_i-\log w_i)(v_i-w_i)\le0.
\]
The first fact controls transverse errors; the second prevents amplification
of relative amplitude errors. In the actual iteration the extra forcing
has finite total integral, so the same comparison costs no waiting-time factor.

Theorem~\ref{thm:main} states the result and its independent parameter
quantifiers. Sections~\ref{sec:filtration} and~\ref{sec:prefix} contain the
all-order entry and prefix extensions. Section~\ref{sec:reference} constructs
and calibrates the reference. Section~\ref{sec:comparison} gives the
all-future comparison and chooses the prefix only after the constants.
Appendix~\ref{app:constants} specifies finite norm bounds and terminating
constant constructions. The scope is the uniform matrix comparison. A full
classification of merger orders for arbitrary chains is a separate question.

%% file: sections/results.tex
\section{Fixed data and the uniform comparison}\label{sec:results}

All matrices are real, and unqualified matrix norms are Frobenius norms.
For $A=U|A|$ invertible, the half-Aluthge transform is
$\Delta(A)=|A|^{1/2}U|A|^{1/2}$.
Let $J_u$ have unit first superdiagonal, and let $W_u$ be bidiagonal with
\[
 (W_u)_{i,i+1}=2\sqrt{i(u-i)},\qquad J_1=W_1=0.
\]
Fix $k\ge2$ and positive sizes $n_1,\ldots,n_k$. Put
\[
 n=\sum_{a=1}^k n_a,\qquad d=k-1,\qquad c_a=\sum_{j=1}^a n_j.
\]
For strictly upper triangular $N$, define the analytic map
\begin{equation}\label{eq:map}
 \T(N)=RNR^{-1},\qquad R^TR=|I+N|,
\end{equation}
where $R$ is upper triangular with positive diagonal. Nilpotence makes $I+N$
invertible. If $H=|I+N|^{1/2}$, then $V=HR^{-1}$ is orthogonal and
$\Delta(I+N)=V[I+\T(N)]V^T$. Iterating this identity specifies the moving
triangular gauge used in the theorem.

Put
\begin{equation}\label{eq:field}
 \CC(Z)=Z^TZ-ZZ^T,\qquad
 \G(Z)=\frac12Z+\frac18[\up\CC(Z),Z],
\end{equation}
where $\up$ takes the strict upper part and half the diagonal. Set
\begin{equation}\label{eq:entrances}
 P=\bigoplus_{a=1}^k W_{n_a},\quad
 \gamma_a=\frac{n_a+n_{a+1}}4,\quad
 C_a=\bigl[2^{n_a+n_{a+1}-2}(n_a-1)!(n_{a+1}-1)!\bigr]^{-1/2}.
\end{equation}
For $A_a>0$, the reference $\Zref_A$ is the unique entire positive
\emph{bidiagonal} solution of $Z'=\G(Z)$ such that its internal first links
tend to those of $P$ as $\tau\to-\infty$ and
\begin{equation}\label{eq:past}
 (\Zref_A)_{c_a,c_a+1}(\tau)\sim A_a e^{\gamma_a\tau}.
\end{equation}
Lemma~\ref{lem:reference} proves existence and uniqueness with these limit-only
conditions.

For $\delta_a>0$ start the actual iteration at
\begin{equation}\label{eq:initial}
 N_0=\bigoplus_{a=1}^kJ_{n_a}+\sum_{a=1}^d\delta_a E_{c_a,c_a+1},\quad
 N_{m+1}=\T(N_m),\quad \mu=\max_a\delta_a.
\end{equation}
\begin{theorem}[Uniform finite-chain comparison]\label{thm:main}
For the fixed sizes and each rational $0<\rho<1/2$, there are constructible
positive rational $C,\eta,\mu_*$ and an integer $m_*\ge1$ such that, for every
positive $\delta$ with $\mu\le\mu_*$ and independently every integer
$m_0\ge m_*$,
\begin{equation}\label{eq:main}
 \sup_{\substack{m\ge m_0\\m\in\mathbb N}}
 \norm{\sqrt m\,N_m-\Zref_{(C_a\delta_a)_{a=1}^d}(\log m)}
 \le C\bigl[(m_0+1)^{-\rho}+\mu^\eta\bigr].
\end{equation}
The constants depend only on the fixed sizes and $\rho$. No lower bound on
an individual joining entry or ratio, and no bound on merger waiting times,
is imposed.
\end{theorem}

Constructible means obtainable by terminating finite algebraic operations,
effective real quantifier elimination and the background-entry search in
Section~\ref{sec:filtration}. It does not assert practical complexity or
evaluated accuracy constants. The auxiliary prefix in the proof may depend
on $\mu,m_0$; the constants and admissibility thresholds precede both.
For $k=1$, put $\mu=0$ and use the isolated-block estimate with reference
$W_n$. If $n=k=1$, both matrices are zero. These cases require no empty-space
inverse. Uniformity as $k$ or $n$ grows, generic upper perturbations,
endpoint rates and optimality of $\eta$ are not asserted.

\paragraph{Notation in the proof.}
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Symbol & Meaning \\\midrule
$Q_m=m+1$, $Z_m=\sqrt{Q_m}N_m$ & discrete scale and rescaled matrix \\
$\Zref_A$, $P$ & prescribed reference and disconnected core \\
$r_{ij},\sigma_{ij},S_m$ & path ratio, weighted ratio, total transverse size \\
$U_I$, $\mathcal A_I$, $A_I$ & class size, update operator, scalar bound \\
$\mathfrak B_{r,\ell}$, $\kappa_{\rm j}$ & Bell polynomial and jet-growth exponent \\
$\mathfrak a_M$, $A_{\rm ent}$ & calibration vector and common entry constant \\
$\nu_M$, $\alpha_i(M)$ & cut derivative and unscaled internal links \\
$Z_m^{\rm hi}$, $\Theta_M$ & higher-diagonal matrix and tube envelope \\
$K$, $e_M$, $\varepsilon(\tau)$ & path matrix, initial log distance, interpolation error \\\bottomrule
\end{tabular}
\end{center}

%% file: sections/filtration.tex
\section{Entry through consecutive cut classes}\label{sec:filtration}

Put $Q_m=m+1$, $Z_m=\sqrt{Q_m}N_m$, and
$M_t(Z)=\sqrt{1+t^2}\T(tZ)/t$, extended at $t=0$.
Then $Z_{m+1}=M_{Q_m^{-1/2}}(Z_m)$.
The following dimension-dependent inputs are those of
\cite[Appendix A, (A.1)--(A.9)]{FourBlock}. We state the needed domains to
make their use for a general chain explicit.

\begin{lemma}[Dimension-dependent inputs]\label{lem:inputs}
On the signed auxiliary cube $\delta\in[-1,1]^d$ there are effective constants
$C_E$ and an integer $B\ge1$ such that (\cite[Appendix A, (A.1)]{FourBlock})
\begin{equation}\label{eq:energy}
 \norm{N_m}^2\le C_E/Q_m,\qquad \norm{Z_m},\norm{W_n}\le B.
\end{equation}
The exact first-link map (\cite[Appendix A, (A.2)]{FourBlock}) is
\begin{equation}\label{eq:multiplier}
 (\T(N))_{i,i+1}=N_{i,i+1}R_{ii}/R_{i+1,i+1}.
\end{equation}
On a fixed matrix ball, for sufficiently small fixed $|t|$, the local forms of \cite[Appendix A, (A.3)--(A.4)]{FourBlock} give
\begin{align}\label{eq:normal}
 M_t(Z)&=Z+t^2\G(Z)+t^3\mathcal E(t,Z),\notag\\
 2\log\frac{(M_t(Z))_{i,i+1}}{Z_{i,i+1}}
 &=t^2\left[1+\frac{\CC_{ii}(Z)-\CC_{i+1,i+1}(Z)}8\right]+O(t^3),
\end{align}
with bounded derivatives of every fixed finite required order. A quotient at
a zero first link means its positive analytic multiplier.

For the rescaled first links $x_i=Z_{i,i+1}$, define
\begin{equation}\label{eq:ratios}
 \Pi_{ij}=\prod_{i\le h<j}x_h,\quad Z_{ij}=r_{ij}\Pi_{ij},\quad
 r_{i,i+1}=1,\quad \sigma_{ij}=B^{j-i-1}r_{ij},\quad
 S=\sum_{j-i\ge2}|\sigma_{ij}|.
\end{equation}
These are our coordinate definitions, with the same normalization as
\cite[Appendix A]{FourBlock}. A \emph{removable ratio} means this quotient's
analytic continuation to a zero denominator, not an arbitrary assigned value.
The path-ratio map extends jointly analytically through any collection of
zero first links (\cite[Appendix A, (A.5) and its proof]{FourBlock}). On $|x_i|\le B$, $|r_{ij}|\le1$, it has the form
\begin{equation}\label{eq:ratio-map}
 \sigma^+=\sigma+t^2\mathcal H(x,\sigma)+t^3\mathcal E_{\rm rel}(t,x,\sigma).
\end{equation}
The distance-$\ell$ linear layer (\cite[Appendix A, (A.6)--(A.7)]{FourBlock}) is
\begin{equation}\label{eq:layer}
 (L_\ell r)_{ij}=-\frac{\ell-1}{2}r_{ij}
 +\frac{x_{i-1}^2r_{i-1,j-1}+x_j^2r_{i+1,j+1}
                   -(x_i^2+x_{j-1}^2)r_{ij}}8,
 \quad j-i=\ell\ge2,
\end{equation}
with absent boundary terms zero. It is Metzler, with column sums at most
$-(\ell-1)/2$ for every choice of first links. The nonlinear bound is \cite[Appendix A, (A.8)]{FourBlock}:
\begin{equation}\label{eq:nonlinear}
 \norm{\mathcal H-L\sigma}_1\le B^2S^2+(B^2/2)S^3.
\end{equation}
For the disconnected background put $P_{\rm int}$ equal to the internal
first links of $P=\bigoplus_a W_{n_a}$. The \emph{core values} are
$x_{\rm int}=P_{\rm int}$ and all internal higher ratios zero. Define its
\emph{hybrid distance} by
\[
 \mathfrak e_m=\norm{x_{{\rm int},m}-P_{\rm int}}_2+
                  \sum_{\text{internal }[i,j)}|\sigma_{ij,m}|.
\]
For every rational $0<b<1/2$ there are effective $A_0,N_{\rm bg}$ with
$\mathfrak e_m\le A_0Q_m^{-b}$ for $m\ge N_{\rm bg}$. This is
\cite[Appendix A, Lemma A.1(4) and its disconnected-convergence proof]{FourBlock},
summed over the present fixed finite list of blocks; a singleton contributes zero.
An \emph{effective index} here is an integer obtained by a terminating
search or the stated finite inequalities, independently of positive joins.
\end{lemma}

\begin{proof}[Justification of the imported scope]
The energy argument requires only initial energy at most $n-1$. Here it is
$n-k+\sum_a\delta_a^2\le n-1$ on the entire signed cube. One may take
\[
 \mathfrak d_n^2=\frac{n(n^2-1)}{12},\quad
 \kappa_E=\frac1{8\mathfrak d_n^2(2n-1)},\quad C_E=\max(n-1,\kappa_E^{-1}),
\]
and $B^2\ge\max(C_E,2n(n^2-1)/3)$.
The polar energy decrement, root/Cholesky expansion and triangular
multiplier identity in \cite[Appendix A]{FourBlock} are matrix identities
with this energy bound; they do not use a four-block decomposition.

For path division, $x_h=0$ gives a zero whole cut of the reconstructed matrix.
Root and positive-diagonal Cholesky preserve the resulting contiguous block
decomposition. Each crossing output vanishes, hence has that analytic factor.
After one division, vanishing on another plane follows by continuity from
its dense nonzero part. Repetition proves joint division at all intersections.
Positive first-link multipliers give the denominator of the ratio update.
The layer and the four structural-type count proving
\eqref{eq:nonlinear} in the cited appendix involve only matrix indices.
For clarity, the imported one-block argument uses the scale-invariant
Lyapunov product $h(N)=\prod_{i=1}^{u-1}N_{i,i+1}^{2i(u-i)}/
\norm N^{2\sum_i i(u-i)}$ for $J_u$, $u\ge2$.
Its logarithmic increment has a nonnegative leading term and a summable
remainder; the resulting normalized-direction convergence, followed by
reciprocal-energy asymptotics, gives $Z_m\to W_u$.
There is no linear first/higher coupling in the cubic field: higher
entries affect first links through squares, and $\G$ preserves bidiagonal
matrices. The ground-state identity \cite[Appendix A, (A.9)]{FourBlock} bounds the
first-link Jacobian by $-I$; the higher-ratio layer has bound $-1/2$.
In a fixed neighborhood this yields, for a dimension-dependent $C_{\rm bg}$,
\[
 \mathfrak e_{m+1}\le(1-1/(2Q_m))\mathfrak e_m+
 C_{\rm bg}\mathfrak e_m^2/Q_m+C_{\rm bg}Q_m^{-3/2}.
\]
Choose $b<a_{\rm bg}<1/2$, a rational radius $r_{\rm bg}$ contained in that neighborhood with
$C_{\rm bg}r_{\rm bg}\le1/2-a_{\rm bg}$, and $Q_{\rm bg}$ with
$C_{\rm bg}/\sqrt Q\le a_{\rm bg}r_{\rm bg}/2$ thereafter.
The \emph{strict local entry test} is
$Q_m\ge Q_{\rm bg}$ and $\mathfrak e_m<r_{\rm bg}/2$.
The radius is invariant and scalar induction gives the stated rate.
The test is algebraic, and exact enumeration terminates by the cited
convergence proof. Sum the one-block estimates to obtain the displayed
hybrid bound for the chain. No positive join enters this test.

Below, a \emph{local chart} means the displayed bounded $(x,\sigma,t)$
coordinates, with $I+tZ$ nonsingular and the positive first-link
multipliers bounded away from zero; near a core its internal links are
also bounded away from zero. The proof of Lemma~\ref{lem:zero-entry}
specifies such a box. \emph{Nonnegative Euler layer diagonals} means
$1+Q^{-1}(L_\ell)_{jj}\ge0$ for each layer coordinate, so the induced
$\ell^1$ step estimate follows from its column sums.
\end{proof}

\subsection{The all-order coefficient identity}

An interval $[i,j)$ crosses either no original cut or a nonempty consecutive
set $I$ of cuts. There are $d(d+1)/2$ possible nonempty classes. Let
$\boldsymbol\sigma_I$ collect the higher weighted ratios in class $I$, and
$U_I=\norm{\boldsymbol\sigma_I}_1$. Empty classes can be omitted.
Write $P_{\rm int}$ for the vector of internal first links of $P$.
Let $y$ collect the internal first-link displacements and internal weighted
ratios, with norm
\[
 \norm y=\norm{x_{\rm int}-P_{\rm int}}_2+
                      \sum_{\text{internal }[i,j)}|\sigma_{ij}|.
\]

\begin{lemma}[Consecutive-cut filtration]\label{lem:filtration}
At all original cut first links zero, the extended ratio update has the exact
form
\begin{equation}\label{eq:filtration}
 \boldsymbol\sigma_I^+=\mathcal A_I(y,t)\boldsymbol\sigma_I
       +F_I\bigl(y,t;(\boldsymbol\sigma_J)_{J\subsetneq I}\bigr)+c_I(y,t).
\end{equation}
The finite polynomial $F_I$ has no constant term. Every monomial uses pairwise
disjoint nonempty consecutive proper classes of $I$; fixed joining components
may supply the remaining cuts. The dependence on the own class is linear.
All coefficients depend only on $y,t$, and the identity holds for arbitrary
finite cross-coordinate values.
\end{lemma}

\begin{proof}
In formal cut variables $\xi_1,\ldots,\xi_d$, write
\[
 Z(\xi)=Z_0+\sum_I\xi_I V_I,\qquad \xi_I=\prod_{a\in I}\xi_a.
\]
The vector $V_{\{a\}}$ includes the joining component fixed at one, as well
as free higher components. Longer $V_I$ have only higher components. Internal
path factors and distance weights are absorbed into these vectors. For any
analytic matrix map $\Phi$, Taylor expansion gives
\begin{equation}\label{eq:coefficient}
 [\xi_I]\Phi(Z(\xi))=
 \sum_{I=I_1|\cdots|I_\ell}
 D^\ell\Phi(Z_0)[V_{I_1},\ldots,V_{I_\ell}],
\end{equation}
where the sum runs over all consecutive decompositions, including one piece.
A contributing square-free monomial selects disjoint sets whose union is
$I$. Their spatial order is unique; the $\ell!$ permutations of a symmetric
derivative cancel Taylor's factorial. There are $2^{|I|-1}$ decompositions,
obtained by choosing separators between successive cuts.

The one-piece term is linear in $V_I$. Every other selected class is proper;
an own-class factor cannot multiply another crossing vector without repeating
a cut degree. Whole-cut division makes \eqref{eq:coefficient} the removable
numerator at zero cuts. Its denominator is the internal path product times
positive first-link multipliers evaluated at the block-diagonal $Z_0$.
It is independent of all cross vectors, so division preserves the assertions.
For any finite cross vector the analytic neighborhood in $\xi$ may shrink,
but its finite coefficient identity remains exact. No bound on that vector
has been assumed.
\end{proof}

The parameter-removable ratios along the discrete family are iterations of
this extended update. For nonzero joining parameters the quotient iteration
is exact; analytic division, also expressed by \eqref{eq:integral-division},
extends both sides continuously to $\delta=0$. Whole-cut invariance keeps
every cut first link zero there, and the limiting quotient is exactly the
coefficient update just proved. Thus it applies to $S_m(0)$ at every step.

Define $\mathcal P_I(U)$ to be the sum of $\prod_{J\in\mathcal A}U_J$ over
all nonempty collections $\mathcal A$ of disjoint nonempty consecutive proper
subintervals of $I$. Gaps are allowed: fixed singleton joining components
supply them. This is a permitted majorant, not a list of necessarily nonzero
terms. For cut lengths $1,2,3,4$ its monomial counts are $0,3,11,32$.
In particular, $U_{12}U_{34}$ is permitted at four cuts, whereas
$U_{12}U_{23}$ repeats a cut and is excluded.

\begin{example}[A disjoint pair-pair channel]\label{ex:mixed}
For sizes $(1,1,2,1,1)$ the core first links are $(0,0,2,0,0)$.
Allow only $r_{14},r_{36},r_{16}$ among the higher ratios.
For the divided cubic commutator, write
\[
 \overline c_{ik}=\sum_{\ell<i}r_{\ell i}r_{\ell k}\Pi_{\ell i}^2
                  -\sum_{\ell>k}r_{i\ell}r_{k\ell}\Pi_{k\ell}^2.
\]
The ratio equation from \eqref{eq:field} is
\[
 r_{ij}'=-\frac{j-i-1}{2}r_{ij}
       +\frac18\sum_{i<h<j}
                (\overline c_{ih}r_{hj}-r_{ih}\overline c_{hj}).
\]
Here $\overline c_{13}=-4r_{14}$ and $\overline c_{46}=4r_{36}$.
Each supplies half the mixed term, giving
\begin{equation}\label{eq:mixed}
 r_{16}'=-2r_{16}-r_{14}r_{36}.
\end{equation}
These factors cross disjoint pairs of cuts; singleton end blocks retain the forcing.
\end{example}

\subsection{Bound coefficients before trajectories}

\begin{lemma}[Zero-parameter entry]\label{lem:zero-entry}
For every rational $0<\rho<1/2$, effective $A_{\rm z},N_{\rm z}$ satisfy
\begin{equation}\label{eq:zero-entry}
 S_M(0)\le A_{\rm z}Q_M^{-\rho},\qquad M\ge N_{\rm z}.
\end{equation}
Here $S_M(0)$ uses the removable ratios at all initial joining parameters
zero; those ratios need not vanish with their matrix entries.
\end{lemma}

\begin{proof}
Use the componentwise internal box
$|x_i-P_{i,i+1}|\le1/4$, $|\sigma_{\rm internal}|\le1/4$.
Nonempty internal first links are at least $7/4$. For coefficient extraction
only, allow each cross coordinate and cut first link in $[-1,1]$.
Reconstructed matrices have norm at most $B_Z=n(B+1)^{n-1}$.
For $|t|\le(16B_Z)^{-1}$, $I+tZ$ has singular values in
$[15/16,17/16]$ and rescaled first-link multipliers between $1/2$ and $2$.

Extract the finite coefficients in \eqref{eq:coefficient} in the weighted
coordinates. On this compact domain, bound their $t^3$ remainders in
\eqref{eq:normal}, their proper-class cubic coefficients, and the first
internal derivatives of their own-class and constant cubic coefficients.
Include all component sums and induced $\ell^1$ operator norms in a common
rational bound $C_{\rm z}\ge1$; Appendix~\ref{app:constants} specifies its
construction. Lemma~\ref{lem:filtration} then extends these coefficient
estimates to every finite cross vector. The compact cross box is not a
bootstrap hypothesis about the unknown trajectory.

At the core, the cubic constant is zero because $\G$ preserves bidiagonal
matrices for every choice of cut links. The exact discrete map may still
have $t^3$ constant and linear terms. Its own-class cubic coefficient is the
restriction $L_I$ of \eqref{eq:layer}. A surviving source can only have its
crossed cuts contained in the target's: losing a cut would require the square
of that zero first link. Restriction to a class removes nonnegative
recipients, so $L_I$ is Metzler with column sums at most $-1/2$.

After a fixed threshold ensuring nonnegative Euler diagonals, the coefficient
bounds imply, with $Q=Q_m$,
\begin{align}\label{eq:class-step}
 U_I^+\le{}&\left[1-\frac1{2Q}
       +\frac{C_{\rm z}(\norm y+Q^{-1/2})}{Q}\right]U_I\notag\\
 &+\frac{C_{\rm z}}Q(\norm y+\mathcal P_I(U))
       +C_{\rm z}Q^{-3/2}(1+\mathcal P_I(U)).
\end{align}
No forcing term on the second line contains $U_I$.
Since the unscaled cubic commutator has degree three, its derivatives of
order four and above vanish. Consequently a decomposition into four or more
pieces contributes only to the $t^3$ remainder, not the $t^2$ coefficient.
The bounds retain those remainder terms.

Set $b_{\rm z}=(\rho+1/2)/2$. By Lemma~\ref{lem:inputs},
$\norm{y_m}\le A_0Q_m^{-b_{\rm z}}$ beyond an effective index.
Choose $N_{\rm z}$ from that background and the coefficient bounds so the
internal box and local chart apply and
$C_{\rm z}(A_0Q^{-b_{\rm z}}+Q^{-1/2})\le1/2-b_{\rm z}$ thereafter.
If every proper class has bound $A_JQ^{-\rho}$, put
$T_I=\mathcal P_I((A_J)_{J\subsetneq I})$. Every monomial is nonempty, so
$\mathcal P_I(U)\le T_IQ^{-\rho}$. Thus
\[
 U_I^+\le(1-b_{\rm z}/Q)U_I+\widehat F_IQ^{-1-\rho},\qquad
 \widehat F_I=C_{\rm z}(A_0+1+2T_I).
\]
For singleton classes $T_I=0$. The scalar induction
\begin{equation}\label{eq:scalar}
 U_I(m)\le A_IQ_m^{-\rho},\qquad
 A_I\ge\max\left(U_I(N_{\rm z})Q_{N_{\rm z}}^\rho,
                           \frac{\widehat F_I}{b_{\rm z}-\rho}\right)
\end{equation}
uses $(1+1/Q)^{-\rho}\ge1-\rho/Q$.
The finite initial divided ratios have the energy-only bound proved in
Section~\ref{sec:prefix}; its proof uses no relative-entry assumption.
Induct by increasing cut length, then add the internal ratios. This gives
\eqref{eq:zero-entry}. Empty internal or cross classes cause no change.
\end{proof}

%% file: sections/prefix.tex
\section{A polynomial prefix on the full signed cube}\label{sec:prefix}

Pointwise analyticity at a fixed prefix does not control a prefix that grows
as the joins shrink. We therefore bound all needed derivatives on
$[-1,1]^d$ before choosing that prefix.

\begin{lemma}[Arbitrary fixed jet order]\label{lem:jets}
Set $r_{\max}=d+2=k+1$. Effective $A_X\ge1$ and an integer $\kappa_{\rm j}\ge1$
satisfy
\begin{equation}\label{eq:jets}
 \sup_{\delta\in[-1,1]^d}\norm{D_\delta^rN_M(\delta)}
                 \le A_XQ_M^{\kappa_{\rm j}},\qquad 0\le r\le r_{\max}.
\end{equation}
For $r\ge1$ these are full multilinear operator norms from Euclidean
parameter space to Frobenius matrix space.
\end{lemma}

\begin{proof}
On the energy ball $\norm N\le B_0=\lceil\sqrt{n-1}\rceil$,
\[
 \norm{(I+N)^{-1}}_{\rm op}\le\sum_{j=0}^{n-1}B_0^j.
\]
Root, Cholesky and inverse therefore have effective finite derivative bounds.
Since $R'(0)[N]=N/2$, $\T(tN)=tN+O(t^3)$; polarization gives
$D\T(0)=I$ and $D^2\T(0)=0$. If $H_3$ bounds $D^3\T$, then
\begin{equation}\label{eq:first-variation}
 \norm{D\T(N_m)}\le1+a_{\rm j}/Q_m,\qquad a_{\rm j}=H_3C_E/2.
\end{equation}
Choose $J_{\rm j}\ge1$ bounding $D^\ell\T$ for
$2\le\ell\le r_{\max}$.
For $Y_r(m)=\sup_\delta\norm{D_\delta^rN_m}$, the multilinear chain rule gives
\begin{equation}\label{eq:bell-step}
 Y_r^+\le(1+a_{\rm j}/Q)Y_r+
 J_{\rm j}\sum_{\ell=2}^r\mathfrak B_{r,\ell}(Y_1,\ldots,Y_{r-\ell+1}).
\end{equation}
The partial exponential Bell polynomial $\mathfrak B_{r,\ell}$ sums the
partitions of the $r$ differentiating slots into $\ell$ blocks. A multiplicity
vector $(m_j)$ has coefficient
\[
 \frac{r!}{\prod_j(j!)^{m_j}m_j!},\qquad
 \sum_jm_j=\ell,\quad\sum_jjm_j=r.
\]
Each multilinear term has norm at most the corresponding product before
summation. Initially $Y_1=1$ because the cut directions are orthonormal, and
$Y_r=0$ for $r\ge2$.

Choose an integer $D_{\rm j}\ge\lceil a_{\rm j}\rceil+2$ and
$s_r=rD_{\rm j}-1$. Put $A_{{\rm j},1}=1$ and, successively,
\begin{equation}\label{eq:jet-constants}
 A_{{\rm j},r}=\max\left(1,
 \frac{J_{\rm j}\sum_{\ell=2}^r
       \mathfrak B_{r,\ell}(A_{{\rm j},1},\ldots)}{s_r-a_{\rm j}}\right).
\end{equation}
A source monomial with $\ell\ge2$ factors has exponent
$rD_{\rm j}-\ell\le s_r-1$.
The increment $(Q+1)^{s_r}-Q^{s_r}\ge s_rQ^{s_r-1}$ pays its source in
\eqref{eq:bell-step}. Induction gives $Y_r\le A_{{\rm j},r}Q^{s_r}$.
Take $\kappa_{\rm j}=r_{\max}D_{\rm j}$ and
$A_X=\max(1,B_0,A_{{\rm j},1},\ldots,A_{{\rm j},r_{\max}})$, including the
zeroth value. This proof uses only energy and the global map, independently
of Lemma~\ref{lem:zero-entry}.
\end{proof}

Let $f_{i,M}>0$ be the multiplier of the initial first link in
$(N_M)_{i,i+1}$, using the divided value at an initial zero cut.
For $\ell_i(N)=\log(R_{ii}/R_{i+1,i+1})$, both its value and first derivative
vanish at zero. A second-derivative bound gives
$|\ell_i(N)|\le L_{\log}\norm N^2$. Sum this along the energy estimate and choose
an integer $b_{\rm m}\ge\max(1,L_{\log} C_E)$. With $c_{\rm m}=2^{-2b_{\rm m}}$,
\begin{equation}\label{eq:positive-f}
 f_{i,M}\ge c_{\rm m}Q_M^{-b_{\rm m}}
                 \quad\text{on the full signed cube}.
\end{equation}
Indeed $\sum_{m<M}Q_m^{-1}\le1+\log Q_M$ and $e<4$.

For a path crossing original cut set $I$, whole-cut invariance yields
\begin{equation}\label{eq:integral-division}
 (N_M)_{ij}=\prod_{a\in I}\delta_a\,g_{ij,M}(\delta),\qquad
 g_{ij,M}=\int_{[0,1]^I}(\partial_I N_M)_{ij}(S_s\delta)\,\dd s,
\end{equation}
where $S_s$ scales crossed coordinates by their integration variables and
leaves the others fixed. Since $\norm{S_s}_{\rm op}\le1$, two derivatives of
$g$ require at most $|I|+2\le d+2$ derivatives in Lemma~\ref{lem:jets}.
The same bounds cover $f$ and its first two derivatives: a cut multiplier
uses one division, while an internal multiplier has initial link one.

The rescaled path ratio is
\begin{equation}\label{eq:prefix-quotient}
 r_{ij,M}=Q_M^{-(j-i-1)/2}g_{ij,M}
                          \prod_{i\le h<j}f_{h,M}^{-1}.
\end{equation}
Reciprocal differentiation and \eqref{eq:positive-f} give a polynomial bound
for its Hessian. Appendix~\ref{app:constants} gives one conservative common
exponent and all dimension factors explicitly. In particular, the finite
initial values in \eqref{eq:scalar} are bounded without a tube assumption:
for any class, with $p=n(n-1)/2$,
\begin{equation}\label{eq:finite-initial}
 U_I(N_{\rm z})\le pB^{n-2}A_Xc_{\rm m}^{-(n-1)}
                      Q_{N_{\rm z}}^{\kappa_{\rm j}+b_{\rm m}(n-1)}.
\end{equation}

Define the calibration vector $\mathfrak a_M$. At an internal link its entry
is $\log((Z_M)_{i,i+1}^2/P_{i,i+1}^2)$; at cut $a$ it is
\begin{equation}\label{eq:calibration-vector}
 \log\frac{(Z_M)_{c_a,c_a+1}^2}
                  {C_a^2\delta_a^2Q_M^{2\gamma_a}}.
\end{equation}
At zero cuts use the positive divided multiplier. The initial cut logarithm
cancels before differentiation: parameter dependence is through $2\log f_{i,M}$
plus constants.
Let $K=K_n$ have diagonal one and neighbor entries $-1/2$, and write
$\knorm z=(z^TK^{-1}z)^{1/2}$. Its least and greatest eigenvalues satisfy
\begin{equation}\label{eq:K}
 \lambda=1-\cos(\pi/n)\ge n^{-2},\qquad
 \Lambda=1+\cos(\pi/n)<2.
\end{equation}

\begin{lemma}[Relative prefix]\label{lem:prefix}
Effective rational $A_{\rm p}\ge1$ and an integer $k_{\rm p}\ge1$ satisfy
\begin{equation}\label{eq:prefix}
 S_M(\delta)+\knorm{\mathfrak a_M(\delta)-\mathfrak a_M(0)}
 \le S_M(0)+A_{\rm p}Q_M^{k_{\rm p}}\sum_{a=1}^d\delta_a^2
\end{equation}
on the full signed cube.
\end{lemma}

\begin{proof}
The quotient and calibration Hessians have polynomial bounds by the preceding
estimates. A diagonal sign conjugation constant on each original block can
reverse any one joining parameter. Root, positive-diagonal Cholesky and $\T$
intertwine it. A ratio's numerator and path product have the same character,
so the extended ratios, multipliers and calibration vector are even in each
parameter. Their gradients vanish at zero. Apply Taylor's integral formula
componentwise, with the full parameter Hessian norms. Only afterwards use
$||u|-|v||\le|u-v|$ in $S_M$. Summing the component bounds with the
$K^{-1}$ norm conversion proves \eqref{eq:prefix}. No derivative of a
nonsmooth absolute-value sum is needed.
\end{proof}

%% file: sections/reference.tex
\section{Prescribed entrances and exact calibration}\label{sec:reference}

On positive bidiagonal matrices, put $v_i=x_i^2/4$ for the first links.
The reference equation \eqref{eq:field} becomes
\begin{equation}\label{eq:LV}
 v'=\diag(v)(\mathbf1-Kv),\qquad v_0=v_n=0.
\end{equation}
The box $0\le v_i\le i(n-i)$ is invariant because
$K(i(n-i))=\mathbf1$. It bounds $\norm{\Zref_A}$ by $B$ and its speed by
$V_B=(B+B^3)/2$.

\begin{lemma}[A finite list of entrances]\label{lem:reference}
For every $A_1,\ldots,A_d>0$, the reference defined by \eqref{eq:past}
exists and is unique in the entire positive bidiagonal class. Effective
constants $H_{\rm e},L_{\rm e},C_{\rm e},h_*>0$ depending only on the sizes
satisfy, with $h_a=A_ae^{\gamma_a\tau}$ and $V_h=\sum_a h_a^2$,
\begin{equation}\label{eq:graded}
 \zeta\le H_{\rm e}V_h,\quad x_{c_a}\le L_{\rm e}h_a,\quad
 |x_{c_a}-h_a|\le C_{\rm e}h_aV_h\qquad(\max_a h_a\le h_*).
\end{equation}
Here $\zeta$ is the Euclidean displacement of the internal first links from
their core values. No lower bound on an entrance amplitude is needed.
\end{lemma}

\begin{proof}
This is the cutoff construction of \cite[Lemma 5.1]{FourBlock} with its
finite-count dependence retained. The internal linearizations at $P$ are
$-D_u^{1/2}K_uD_u^{1/2}$, where $D_u=\diag(j(u-j))$ for a block of size $u$.
The ground-state identity \cite[Appendix A, (A.9)]{FourBlock} makes them
symmetric with eigenvalues at most $-1$. At cut $a$, the two neighboring core
link squares are $4(n_a-1)$ and $4(n_{a+1}-1)$, with missing neighbors zero.
The first-link equation
\[
 x_i'=x_i/2+x_i(x_{i-1}^2-2x_i^2+x_{i+1}^2)/16
\]
therefore gives rate $\gamma_a$ in \eqref{eq:entrances}.

On $\zeta+\sum_a x_{c_a}\le1$, cubic expansion and parity give a rational
$C_0\ge1$ such that
\begin{equation}\label{eq:reference-rem}
 \norm{R_{\rm int}}\le C_0(\zeta^2+\sum_a x_{c_a}^2),\quad
 |R_{{\rm cut},a}|\le C_0(\zeta+\sum_b x_{c_b}^2)x_{c_a}.
\end{equation}
Set $g=\min_a\gamma_a\ge1/2$ and choose
\[
 L_{\rm e}=2,\qquad H_{\rm e}=1+16C_0L_{\rm e}^2,\qquad
 C_{\rm e}=\frac{C_0L_{\rm e}(H_{\rm e}+L_{\rm e}^2)}{2g}.
\]
Choose a positive dyadic $h_*\le1$ with
\begin{equation}\label{eq:reference-small}
 dH_{\rm e}h_*^2+dL_{\rm e}h_*\le\tfrac12,\quad
 8dC_0H_{\rm e}h_*^2\le1,\quad dC_{\rm e}h_*^2\le\tfrac14.
\end{equation}
Start at $-T$ with internal links $P$ and cuts $h_a(-T)$. Under the
provisional first two bounds of \eqref{eq:graded}, internal forcing is at
most $C_0(dH_{\rm e}^2h_*^2+L_{\rm e}^2)V_h$. Stable convolution, even with
the weakened kernel $e^{-(\tau-s)/2}$, bounds its effect by
$2C_0(dH_{\rm e}^2h_*^2+L_{\rm e}^2)V_h\le H_{\rm e}V_h/2$.
For a cut, variation of constants gives
\[
 |x_{c_a}-h_a|\le C_0L_{\rm e}(H_{\rm e}+L_{\rm e}^2)h_a
                 \int_{-T}^{\tau}V_h(s)\,\dd s
              \le C_{\rm e}h_aV_h.
\]
Each squared exponential integrates with denominator at least $2g$.
Equation~\eqref{eq:reference-small} improves the cut upper bound to
$5h_a/4$, and the domain bound has strict slack. First exit closes the
bootstrap uniformly in $T$ wherever $\max h_a\le h_*$.

For sufficiently early cutoffs the initial data lie in the invariant full
box: a local core is bounded by the corresponding global core, and every
$h_a(-T)$ tends to zero. Bounded derivatives and diagonal compactness on
finite time intervals yield an entire limit. The graded bounds give the
prescribed past limits and positive cut links; internal positivity holds
in the early chart, and multiplicative evolution preserves all positivity
forward. Empty internal spaces from singleton blocks cause no change.

For uniqueness, let $v,w$ be two such positive solutions and put
$\xi=\log v-\log w$. Exactly,
\begin{equation}\label{eq:log-monotone}
 \frac12(\xi^TK^{-1}\xi)'
 =-\sum_i(\log v_i-\log w_i)(v_i-w_i)\le0.
\end{equation}
The past log ratios tend to zero, internally by the positive common core
and at cuts by equal entrances. Sending the earlier time to $-\infty$
gives zero norm at every finite time. No stronger decay normalization is used.
\end{proof}

\subsection{Each original cut sees its two neighbors}

The product machinery is inherited from \cite[Section 4]{Separated} and
\cite[Section 5.2]{FourBlock}. We rederive its exact normalization because it
fixes every entrance, including singleton boundaries.
At all initial parameters zero, consider adjacent original sizes $u,v$.
Write $C_{u,v}$ for the constant in \eqref{eq:entrances} with adjacent sizes
$u,v$.
Let $\nu_M$ be the derivative of that unscaled cut first link, and $\alpha_i(M)$
the unscaled internal links in these two blocks. Assign weights
$\theta_i=i/u$ on the left and $\theta_{u+j}=(v-j)/v$ on the right.
The weighted first-link multiplier logarithms telescope to
\[
 \frac1u\sum_{i=1}^u\log R_{ii}-\log R_{uu},\qquad
 \log R_{u+1,u+1}-\frac1v\sum_{i=u+1}^{u+v}\log R_{ii}.
\]
Each background Cholesky block has determinant one since
$\det|I+N_{\rm block}|=1$. The cut derivative cancels the two boundary
terms, so, at every finite prefix,
\begin{equation}\label{eq:product}
 \nu_M\prod_{\rm internal}\alpha_i(M)^{\theta_i}=1.
\end{equation}
Other disconnected blocks do not enter. A singleton gives an empty product.
Writing $\gamma_{u,v}=(u+v)/4$, we have
$\sum\theta_i=(u+v-2)/2=2\gamma_{u,v}-1$.
Let $\omega_i$ be the corresponding internal core first links. Their symmetry gives
\[
 \prod_{\rm internal}\omega_i^{\theta_i}
      =[2^{u+v-2}(u-1)!(v-1)!]^{1/2}=C_{u,v}^{-1}.
\]
For $z_i=\sqrt{Q_M}\alpha_i(M)$, \eqref{eq:product} becomes
\begin{equation}\label{eq:product-scaled}
 \frac{\sqrt{Q_M}\nu_M}{C_{u,v}Q_M^{\gamma_{u,v}}}
             =\prod_{\rm internal}(z_i/\omega_i)^{-\theta_i}.
\end{equation}
This is exact cancellation for every $M$, with no fitted amplitude or time
shift.

Each zero-cut calibration logarithm is therefore a fixed weighted sum of
internal errors. Using the background rate and internal links at least
$7/4$, a conservative bound is
$\knorm{\mathfrak a_M(0)}\le2n^3A_0Q_M^{-b_{\rm z}}$.
Lemmas~\ref{lem:zero-entry} and~\ref{lem:prefix}, after enlarging $N_{\rm z}$,
give a rational $A_{\rm ent}\ge1+A_{\rm p}+A_{\rm z}+2n^3A_0$ such that
\begin{equation}\label{eq:actual-entry}
 S_M(\delta)+\knorm{\mathfrak a_M(\delta)}
 \le A_{\rm ent} Q_M^{-\rho}+A_{\rm ent} Q_M^{k_{\rm p}}\sum_a\delta_a^2,
 \qquad M\ge N_{\rm z}.
\end{equation}

At $\tau=\log Q_M$ put $h_a=C_a\delta_aQ_M^{\gamma_a}$.
Let $e_M$ be the $K^{-1}$ distance between actual and reference
\emph{squared-link logarithms} at this time. The reference squared links
are normalized as $w_i=x_{{\rm ref},i}^2/4$.
By \eqref{eq:graded}, the bound $|\log(1+z)|\le2|z|$ for $|z|\le1/2$,
and internal core links at least two, their logarithmic deviation from past
asymptotic squared links is at most $C_{\rm ref}\sum_a h_a^2$ in the
$K^{-1}$ norm. A rational
$C_{\rm ref}\ge n^2\max(2H_{\rm e},4C_{\rm e})$ suffices.
Thus, whenever $M\ge N_{\rm z}$ and $\max h_a\le h_*$,
\begin{equation}\label{eq:full-entry}
 S_M+e_M\le A_{\rm ent} Q_M^{-\rho}
       +A_{\rm ent} Q_M^{k_{\rm p}}\sum_a\delta_a^2
       +C_{\rm ref}\sum_a C_a^2\delta_a^2Q_M^{2\gamma_a}.
\end{equation}
The common division by four cancels from the logarithmic distance.

%% file: sections/comparison.tex
\section{The whole future and the prefix choice}\label{sec:comparison}

After relative entry, the designated cuts no longer appear in the estimates.
We state the dimension-only argument of \cite[Section 6.1]{FourBlock} with
the actual and reference variables specified.

\subsection{A tube with finite total forcing}

Let $C_s$ bound the weighted remainder in \eqref{eq:ratio-map} on
$|x_i|\le B$, $S\le1$, and put $s_*=(8B^2)^{-1}$. Choose an effective $Q_*$
so the local chart applies, the Euler layer diagonals are nonnegative, and
$C_s/\sqrt Q\le s_*/16$ for $Q\ge Q_*$.

\begin{lemma}[Transverse tube]\label{lem:tube}
If $Q_M\ge Q_*$ and $S_M\le s_*/2$, then, for all $m\ge M$,
\begin{align}\label{eq:tube}
 S_m&\le(Q_M/Q_m)^{1/4}\Theta_M,\qquad
 \Theta_M=S_M+8C_sQ_M^{-1/2}\le s_*,\notag\\
 \norm{Z_m^{\rm hi}}&\le BS_m,\qquad
 \sum_{m\ge M}\Delta\tau_m\norm{Z_m^{\rm hi}}^2\le3B^2\Theta_M^2.
\end{align}
Here $Z_m^{\rm hi}$ is the higher-diagonal part of $Z_m$ and
$\Delta\tau_m=\log(Q_{m+1}/Q_m)$.
\end{lemma}
\begin{proof}
While $S_m\le s_*$, the layer and nonlinear bounds give
\[
 S_{m+1}\le(1-5/(16Q_m))S_m+C_sQ_m^{-3/2}.
\]
The scalar upper map is inward at $s_*$, so first exit preserves the tube.
Weaken $5/16$ to $1/4$ and use
$\prod_{j=a}^{m-1}(1-1/(4Q_j))\le(Q_a/Q_m)^{1/4}$.
A source at $a$ has product starting at $a+1$;
$\sum_{q\ge Q}q^{-5/4}\le5Q^{-1/4}$ and $5\,2^{1/4}<8$ give the first
bound. Since $|Z_{ij}|\le B|\sigma_{ij}|$,
$\Delta\tau_m\le Q_m^{-1}$ and
$\sum_{q\ge Q}q^{-3/2}\le3Q^{-1/2}$ give the remaining two.
\end{proof}

\begin{proposition}[Direct all-time comparison]\label{prop:comparison}
After increasing $Q_*$ effectively, the hypotheses of Lemma~\ref{lem:tube}
imply, for integers $m_0\ge M\ge1$,
\begin{equation}\label{eq:direct}
 \sup_{m\ge m_0}\norm{\sqrt m\,N_m-\Zref_{(C_a\delta_a)}(\log m)}
 \le C_D(e_M+S_M+Q_M^{-1/2}+1/m_0),
\end{equation}
where $C_D$ depends only on fixed dimension and chart bounds.
\end{proposition}

\begin{proof}
For the actual matrix let $v_{m,i}=(Z_m)_{i,i+1}^2/4$, $u_m=\log v_m$, and
\[
 b_{m,i}=\sum_{j<i-1}(Z_m)_{j,i}^2-\sum_{j>i+1}(Z_m)_{i,j}^2,
 \qquad \varphi_{m,i}=(b_{m,i}-b_{m,i+1})/8.
\]
Each higher-entry square contributes with opposite signs to two $b$
coordinates, so
\begin{equation}\label{eq:forcing}
 \knorm{\varphi_m}\le\norm{Z_m^{\rm hi}}^2/(2\sqrt\lambda).
\end{equation}
The multiplier expansion \eqref{eq:normal} gives
\begin{equation}\label{eq:log-step}
 u_{m+1}-u_m=\Delta\tau_m(\mathbf1-Kv_m+\varphi_m)+r_m,
 \qquad\knorm{r_m}\le C_RQ_m^{-3/2}.
\end{equation}
Replacing $Q_m^{-1}$ by $\Delta\tau_m$ costs $O(Q_m^{-2})$.

Interpolate $u$ linearly on $\tau_m=\log Q_m$. Its endpoint exponentials
are bounded by $B^2/4$, so their interpolated values are too.
The inequality $\Delta\tau_m\ge1/(2Q_m)$ bounds $u'$ without dividing by a
small first link. Hence almost everywhere
\begin{equation}\label{eq:interpolation}
 u'=\mathbf1-Ke^u+\varphi_m+\varepsilon(\tau),\qquad
 \knorm{\varepsilon(\tau)}\le C_{\log}Q_m^{-1/2}.
\end{equation}
For example, using \eqref{eq:K}, the rational choices
$G_B=n^2+nB^2$, $G_1=G_B+2C_R$ and
$C_{\log}=2C_R+(B^2/2)G_1$ suffice.

Write $w_i=x_{{\rm ref},i}^2/4$ for the reference and $\xi=u-\log w$.
The forced version of \eqref{eq:log-monotone} gives
\[
 \frac12(\xi^TK^{-1}\xi)'
 \le\knorm\xi\,\knorm{\varphi_m+\varepsilon}.
\]
Regularize the norm at zero and integrate. Equations~\eqref{eq:tube},
\eqref{eq:forcing} and~\eqref{eq:interpolation} imply, over the whole future,
\begin{equation}\label{eq:future-log}
 \knorm{\xi(\tau)}\le e_M+\frac{3B^2\Theta_M^2}{2\sqrt\lambda}
                                     +3C_{\log}Q_M^{-1/2}.
\end{equation}
This is non-expansion with integrable forcing. No positive contraction rate
is asserted and no factor measuring a waiting interval is introduced.
The $t^3$ scaled defect gives the integrable $Q^{-1/2}$ forcing in log time;
the half-unit layer rate explains the strict $\rho<1/2$ used in the
entry induction. No endpoint or practical-size error constant is claimed.

At the knots, the derivative of $2e^{u_i/2}$ between compared values is at
most $B/2$, and $\norm\xi_2\le\sqrt\Lambda\knorm\xi$. Add higher entries and
use $\Theta_M^2\le \Theta_M$. Changing $\sqrt{m+1},\log(m+1)$ to $\sqrt m,\log m$
costs at most $(B+V_B)/m_0$. For instance, with $C_t=B+3nB^3/2$, a rational
\[
 C_D\ge\max(C_t,B,8C_sC_t+3BC_{\log},B+V_B,1)
\]
proves \eqref{eq:direct}. The proof uses no minimum reference coordinate,
accumulated conjugator or general shadowing theorem.
\end{proof}

\subsection{Constants before parameters}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Construct all preceding constants first. Set
\begin{align}\label{eq:assembly}
 J_{\rm p}&=\max(k_{\rm p},\max_a\lceil2\gamma_a\rceil,1),
 &\chi&=(J_{\rm p}+1)^{-1},&\eta&=\rho\chi,\notag\\
 H_{\rm p}&=d\,2^{k_{\rm p}}A_{\rm ent},
 &H_{\rm r}&=C_{\rm ref}\sum_a2^{\lceil2\gamma_a\rceil}C_a^2,
 &H_{\rm h}&=2^{\lceil\max_a\gamma_a\rceil}.
\end{align}
Let $H_{\rm tot}=A_{\rm ent}+H_{\rm p}+H_{\rm r}$ and
$N_{\rm ent}=\max(1,N_{\rm z},Q_*)$.
Choose an integer $m_*\ge N_{\rm ent}$ with
$A_{\rm ent}(m_*+1)^{-\rho}\le s_*/8$, and a positive dyadic $\mu_*$ no larger than
\begin{equation}\label{eq:thresholds}
 \tfrac12,\qquad (N_{\rm ent}+1)^{-1/\chi},\qquad
 (h_*/H_{\rm h})^2,\qquad [s_*/(8H_{\rm tot})]^{1/\eta}.
\end{equation}
Only now, for $\mu\le\mu_*$ and $m_0\ge m_*$, set
$M=\min(m_0,\lfloor\mu^{-\chi}\rfloor)$ and $Q=M+1$.
Both branches satisfy
\begin{equation}\label{eq:floor}
 M\ge N_{\rm ent},\quad
 \min(m_0+1,\mu^{-\chi})\le Q\le2\mu^{-\chi},\quad
 Q^{-\rho}\le(m_0+1)^{-\rho}+\mu^\eta.
\end{equation}
As $\sum_a\delta_a^2\le d\mu^2$ and $2-\chi J_{\rm p}>1$,
\begin{align}\label{eq:small-terms}
 A_{\rm ent} Q^{k_{\rm p}}\sum_a\delta_a^2&\le H_{\rm p}\mu,\notag\\
 C_{\rm ref}\sum_a C_a^2\delta_a^2Q^{2\gamma_a}&\le H_{\rm r}\mu,\qquad
 \max_a C_a\delta_aQ^{\gamma_a}\le H_{\rm h}\mu^{1/2}\le h_*.
\end{align}
Here $C_a\le1$ and $C_a^2$ is rational. Since $\eta<1$, entry estimate
\eqref{eq:full-entry} gives
\[
 S_M+e_M\le A_{\rm ent}(m_0+1)^{-\rho}+H_{\rm tot}\mu^\eta\le s_*/4.
\]
The time and join thresholds bound its two terms by $s_*/8$.
Thus every hypothesis of Proposition~\ref{prop:comparison} holds.
Finally $Q^{-1/2}\le Q^{-\rho}$ and
$1/m_0\le2(m_0+1)^{-\rho}$ prove \eqref{eq:main}, for example with
$C\ge C_D(A_{\rm ent}+3+H_{\rm p}+H_{\rm r})$.

The auxiliary $M$ depends on the data only after all constants have been
chosen; it does not couple the admissible $\mu,m_0$. For $k=1$, let $\mathfrak e_m$ be the isolated-block hybrid distance
in Lemma~\ref{lem:inputs}, with $b=\rho$. Since
$|Z_{ij,m}|\le B|\sigma_{ij,m}|$ for higher entries,
\[
 \norm{Z_m-W_n}\le(1+B)\mathfrak e_m,\qquad
 \norm{\sqrt m N_m-W_n}
 \le(1+B)A_0Q_m^{-\rho}+B/(2m).
\]
The last term follows from $\norm{Z_m}\le B$ and
$1-\sqrt{m/(m+1)}\le1/(2m)$. Choose the separate-case $m_*$ at least
$N_{\rm bg}$, and enlarge $C$ to absorb the $m^{-1}$ term.
This gives the stated Frobenius estimate without an empty-space inverse.
If $n=k=1$, the matrix is zero throughout.
\end{proof}

%% file: sections/assurance.tex
\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection*{Scope and further directions}
The result fixes the number and sizes of real Jordan blocks, uses positive
joining entries in a chain, and compares ordinary half-Aluthge iteration in
the moving triangular gauge of \eqref{eq:map}. Constants are uniform in
positive join ratios and observation times after the stated independent
thresholds. No uniformity in growing dimension, generic upper perturbations,
optimal or endpoint rates, practical evaluated constants, or full classification
of arbitrary-chain merger hierarchies is claimed. Effective small-dimensional
tolerance bounds and such classifications are separate directions.

\subsection*{Research standard, status and verification}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), version 2.6, editorial edition 2, as his own published research and
verification protocol \cite{AIMR}. The principal theorem has candidate status:
the conventional argument and finite checks support a provisional result,
without verification sufficient to treat it as established. Its analytic
trust base includes the cited dimension-only matrix and isolated-block
arguments, standard ODE existence and compactness, analytic division, and
effective real quantifier elimination. No formalization or rigorous numerical
certificate of the general theorem is supplied. The matching Public Research
Assurance Record in \nolinkurl{assurance/PUBLIC_RESEARCH_ASSURANCE_RECORD.md}
maps the theorem to these arguments and the actual checked scopes. A substantive adversarial AI review examined the complete first draft;
the source-bound review and its remaining trusted imports are recorded in
the support. The first draft's eligible fresh-context exposition assessment identified
required clarifications. A focused proof-aware readback of Revision 2 checked
those clarifications; the support records its residual editorial corrections
and the actual review contexts and limits.

\subsection*{AI assistance and actual human assessment}
OpenAI ChatGPT/Codex assisted substantively with derivation, proof development,
programming, source assessment and exposition. Claude (Anthropic) provided
adversarial AI review of the first draft, including a fresh-context
specialist-readability assessment, and a focused proof-aware readback of
Revision 2. The report records their scopes and limits. The author directed the target,
scope and checks and retains responsibility for release decisions and
corrections. No human mathematical examination of this finite-chain theorem
is recorded. The authoring checks of specialist readability follow the
organization guide \cite{WritingGuide}; they are not an independent exposition
audit or evidence that a human has reconstructed the proof.

\subsection*{Tools and computational resources}
The support uses Python integer and rational arithmetic for finite structural
and coefficient checks, and NumPy double precision for sampled actual/reference
comparisons. These are diagnostics, not premises replacing the analytic proof.
The argument can be inspected without code, a solver or an external AI service.
The report records the software, measured run scopes and resource controls;
the general constructible constants have not been evaluated.

\subsection*{Reproducibility and supporting material}
The accompanying support archive is
\par\noindent\suppname.
It identifies this Version 1 article, its editable LaTeX sources, the
claim/dependency map and reproduction guide \nolinkurl{README.md}.
The Verification and Reproducibility Report is
\par\noindent\mbox{\nolinkurl{report/VERIFICATION_AND_REPRODUCIBILITY_REPORT.md}}.
It separates
proof inspection, quick identity/exact-model checks and deeper floating
reproduction, including limitations. A manifest check establishes file identity,
not mathematics. The archive includes the exact cited four-block edition and
the finite-chain proof record; no private conversation is required.

\subsection*{Reuse and declarations}
Original text, code and diagnostic data are offered under CC0 1.0 Universal.
Cited and third-party materials retain their applicable rights.

\subsection*{Corrections}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Released editions will be preserved, with
substantive corrections linked to the versions they affect.

%% file: sections/constants.tex
\section{Finite norm bounds and constant construction}\label{app:constants}

\subsection{One explicit relative-prefix recipe}

With $\kappa_{\rm j},A_X,b_{\rm m},c_{\rm m}$ as in Section~\ref{sec:prefix}, set
\begin{align}\label{eq:inverse-constants}
 E_{\rm p}&=2\kappa_{\rm j}+3b_{\rm m},\notag\\
 A_{\rm inv}&=c_{\rm m}^{-1}+2A_Xc_{\rm m}^{-2}
                                      +2A_X^2c_{\rm m}^{-3},\qquad
 A_q=\max(1,A_X,A_{\rm inv}).
\end{align}
The multiplier reciprocal and its first two derivatives are bounded by
$A_{\rm inv}Q^{E_{\rm p}}$: use
\[
 D(f^{-1})=-Df/f^2,\qquad
 D^2(f^{-1})=2Df\,Df/f^3-D^2f/f^2.
\]
Integral division bounds $g$ and both derivatives by $A_XQ^{\kappa_{\rm j}}$.
There are at most $n$ factors in \eqref{eq:prefix-quotient}. A second product
derivative has at most $n^2$ ordered placements, including both derivatives
on one factor. Thus a common weighted ratio Hessian bound is
\[
 B^{n-2}n^2A_q^nQ^{nE_{\rm p}}.
\]
The component calibration Hessian is at most
$2(A_Xc_{\rm m}^{-1}+A_X^2c_{\rm m}^{-2})Q^{2\kappa_{\rm j}+2b_{\rm m}}$.
There are fewer than $n^2$ higher entries; the vector and $K^{-1}$ norm
conversions are bounded by $n^2$. Consequently the following safe choices
suffice in Lemma~\ref{lem:prefix}:
\begin{align}\label{eq:prefix-constants}
 k_{\rm p}&=nE_{\rm p},\notag\\
 A_{\rm p}&\ge1+n^4B^{n-2}A_q^n
                   +2n^2(A_Xc_{\rm m}^{-1}+A_X^2c_{\rm m}^{-2}).
\end{align}
Taylor's factor $1/2$ has been discarded with slack. These are conservative
finite recipes, not optimal exponents or practical error constants.

\subsection{Coefficients and analytic bounds}

The coefficient construction for $C_{\rm z}$ is finite. Generate the
consecutive decompositions in \eqref{eq:coefficient}, expand each singleton
vector into fixed joining and free higher parts, and collect component
monomials. Divide the known whole-cut factors and positive multiplier
denominators. For each coefficient, bound its normalized $t^3$ remainder,
its proper-class cubic coefficient, and the internal derivatives of its
own-class and constant cubic coefficients on the compact box in
Lemma~\ref{lem:zero-entry}. Sum the weighted component bounds and induced
$\ell^1$ class-operator bounds. Enlarge coordinate derivative sums by $n$
when converting internal first-link $\ell^1$ displacement to the hybrid
norm. A rational enlargement of these finite sums gives $C_{\rm z}$.
The estimate is made before evaluating any unknown cross trajectory.

For effectivity, the graph of $\T$ has polynomial equations with unique
positive branches. Use a symmetric positive $P_N$ with
$P_N^2=(I+N)^T(I+N)$, upper positive-diagonal $R$ with $R^TR=P_N$, and
output $Y$ satisfying $YR=RN$. Derivatives use the invertible Sylvester
operator $V\mapsto P_NV+VP_N$ and the upper Cholesky operator
$V\mapsto R^TV+V^TR$. The energy and local coefficient domains have the
explicit singular-value margins already stated.

On each compact domain, enumerate integer bounds for the required finite
derivative components and decide their real-algebraic sentences by effective
quantifier elimination \cite[Theorem 2.1 and Section 2.1.1]{Basu}. Compact analyticity proves
termination. For matrix-space dimension $p=n(n-1)/2$, a component derivative
bound $M_j$ gives the rational multilinear enlargement $p^{j+1}M_j$.
The closure of a quotient graph off its zero planes is its removable
analytic graph; difference-quotient limits specify its finite derivatives.
The same construction applies to normalized $t$ remainders. Derivatives of
logarithms are rational in positive multipliers. In particular the
logarithmic $t^3$ remainder is bounded through its third derivative and
Taylor's integral remainder; no algebraic graph for the logarithm itself
is assumed.

The prefix order $r_{\max}=k+1$ is separate from the derivative lists needed
for coefficient and path-remainder extraction. Those lists are generated
by the finite formulas above; no universal order cap is imposed. Background
entry uses a strict algebraic test and a search terminating by isolated-block
convergence. Rational-power threshold tests are decidable by clearing
denominators of exponents. No quantifier-elimination constant generator or
numerical certificate has been executed here.

The dependency order is acyclic: energy/global derivatives give the jets
and multiplier bounds; background convergence and compact coefficients give
the zero-cut threshold; energy-only finite divided jets start its cut-length
induction. These yield $A_{\rm z},A_{\rm p},k_{\rm p}$. Reference construction
and exact calibration give entry, and dimension-only local bounds give
$Q_*,C_D$. Only then are $C,\eta,m_*,\mu_*$ chosen. The positive data
$\delta,m_0$ and auxiliary $M$ enter last. No minimum join, ratio or waiting
time enters any earlier constant.